\documentclass[12pt,a4paper]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage[a4paper,margin=26mm]{geometry}
\usepackage[hidelinks]{hyperref}

\newcommand{\UC}{UC}
\newcommand{\F}{\mathcal F}
\newcommand{\card}[1]{\left|#1\right|}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\title{\Large An Answer to a Question on Union-Closed Families}
\author{Alessio Faretra\thanks{Affiliation: University of Trento, Trento, Italy.
Email: \texttt{alessio.faretra@studenti.unitn.it}.
}}
\date{}

\begin{document}
\hyphenpenalty=10000
\maketitle

\begin{abstract}
We answer Question 2.2 of Bouchard \cite{Bouchard2024} affirmatively, thereby proving that $UC_x$ holds for every union-closed family with a nonempty \(n\)-element universe and every integer \(1\leq x\leq\lfloor n/2\rfloor+1\). The proof relies on an intersection lemma for finite indexed families of finite sets: if \(c,m\geq1\) and
\[
m\geq\left|\bigcup_{i\in[m]}C_i\right|+c,
\]
then there exists a nonempty set of indices \(K\subseteq[m]\) such that
\[
\left|\bigcap_{i\in K}C_i\right|=|K|-c.
\]

\end{abstract}

\section{Introduction}

A family of sets $\mathcal{A}$ is \emph{union-closed} if it is finite and nonempty, with finite member sets (at least one of which is nonempty), such that $A\cup B\in\mathcal{A}$ for every $A,B\in\mathcal{A}$. When discussing union-closed families, we identify the
universe $\bigcup_{A\in\mathcal{A}}A$ with
\mbox{the set $[n]:=\{j \in \mathbb{N}:1\leq j\leq n\}$}. For $B\subseteq[n]$, write
\[
  \mathcal{A}_B:=\{A\in\mathcal{A}:B\subseteq A\},
  \qquad
  \mathcal{A}_{\underline B}:=\{A\in\mathcal{A}:A\cap B=\emptyset\}.
\]
For a finite set $S$, $\binom{S}{k}$ denotes the family of its
$k$-element subsets. Bouchard~\cite{Bouchard2024} considers the
assertions
\[
  \UC_x:\quad
  \exists B\in\binom{[n]}{n-x+1}:
  |\mathcal{A}_B|\ge|\mathcal{A}_{\underline B}|,
  \qquad x\in[n].
\]
In particular, $\UC_n$ is Frankl's union-closed sets conjecture:
some element of the universe belongs to at least $\frac{1}{2}|\mathcal{A}|$ member sets \cite{2}.

Several approaches to Frankl's conjecture have led to partial results. Recent work has focused, in particular, on information-theoretic methods, which have yielded nontrivial lower bounds on the maximum frequency of an element in a union-closed family. In \cite{4}, Gilmer initiated this line of work by proving a constant lower bound of $0.01 |\mathcal{A}|$. W. Sawin \cite{5} improved this result up to $\epsilon|\mathcal{A}|$, where $\epsilon=\frac{3-\sqrt{5}}{2}\approx0.38196601125$. These approaches have yielded lower bounds reaching approximately $0.383$ (see \cite{6}). Although these results remain short of the conjectured bound, they illustrate the progress achieved through this approach. For a broader overview of the conjecture, we refer to Bruhn and Schaudt \cite{3}.

Bouchard \cite{Bouchard2024} proves $UC_x$ for $1\leq x\leq\lceil n/3\rceil+1$. Moreover, his Proposition 2.3 shows that an affirmative answer to Question 2.2 would imply $UC_x$ for $1\leq x\leq\lfloor n/2\rfloor+1$. In this paper, we answer Question 2.2 affirmatively by proving an intersection lemma for finite indexed families of finite sets. Applying the lemma to complements in a suitably enlarged universe yields the desired answer, and Bouchard's Proposition 2.3 then gives the stated range of validity of $UC_x$.

\section{The intersection lemma}

\begin{lemma}
\label{lemma}
Let $c,m\ge1$ be natural numbers, $\{C_i\}_{i\in[m]}$ be an indexed
family of finite sets such that
$m\ge\card{\bigcup_{i\in[m]}C_i}+c$. Then there exists a nonempty subset
$K\subseteq[m]$ such that
\[
  \card{\bigcap_{i\in K}C_i}=|K|-c.
\]
\end{lemma}

\begin{proof}
We first show that the case $c=1$ implies the general case. To this end, assume that the lemma holds for $c=1$, for every $m\geq 1$.
Fix $c\ge2,m\ge1$ and let $\{A_i\}_{i\in [m]}$ be an indexed family satisfying $m \geq \left | \bigcup_{i \in [m]} A_i \right|+c$.
Without loss of generality, we may assume
$\bigcup_{i\in[m]}A_i=[r]$, for some $r\le m-c$.
Consider the family $\{A_i'\}_{i\in[m]}$, where
$A_i':=A_i\cup\{r+1,\ldots,r+c-1\}$.
Then $\card{\bigcup_{i\in[m]}A_i'}=r+c-1$, so
$m\ge\card{\bigcup_{i\in[m]}A_i'}+1$.
Thus, by assumption, there exists a nonempty subset
$K'\subseteq[m]$ such that
\[
  \card{\bigcap_{i\in K'}A_i'}=|K'|-1.
\]
Therefore
\[
\begin{aligned}
  \card{\bigcap_{i\in K'}A_i}
  &=\card{\bigcap_{i\in K'}(A_i'\setminus\{r+1,\ldots,r+c-1\})}\\
  &=\card{\left(\bigcap_{i\in K'}A_i'\right)
      \setminus\{r+1,\ldots,r+c-1\}}\\
  &=|K'|-1-(c-1)\\
  &=|K'|-c.
\end{aligned}
\]

Thus, it suffices to prove the case $c=1$.
For $m\geq1$, let $\{C_i\}_{i \in [m]}$ be an indexed family satisfying $m\geq n+1$, where $n=\card{\bigcup_{i\in[m]}C_i}$. If $n=0$, all sets in the family are empty, and we may take
$K=\{1\}$. Therefore suppose that $n\ge1$.

We proceed by strong induction on $n$, assuming that the lemma holds, when $c=1$, for all indexed families $\{E_i\}_{i\in[l]}$ with
$l\ge1$, $l\ge\card{\bigcup_{i\in[l]}E_i}+1$ and
$\card{\bigcup_{i\in[l]}E_i}<n$.
If there exists $j\in [m]$ such that $C_j=\emptyset$, then we may take $K=\{j\}$.
Hence, we may assume that $C_i\ne\emptyset$ for all $i\in [m]$.

\begin{samepage}
For $x\in\bigcup_{i\in[m]}C_i$ we write
$d(x):=\card{\{i\in[m]:x\in C_i\}}$.
Suppose that for all $i\in[m]$ and all $x\in C_i$, $d(x)\le|C_i|$, then
\[
\begin{aligned}
  n&=\sum_{i=1}^m\sum_{x\in C_i}\frac1{d(x)}\\
   &\ge\sum_{i=1}^m\sum_{x\in C_i}\frac1{|C_i|}\\
   &=\sum_{i=1}^m\frac1{|C_i|}\sum_{x\in C_i}1\\
   &=m
\end{aligned}
\]
\end{samepage}
which contradicts the assumption, so there exists $i_0\in[m]$ and
$x_0\in C_{i_0}$ with  $d(x_0)>|C_{i_0}|$.

\begin{samepage}
Let $J:=\{i\in[m]\setminus\{i_0\}:x_0\in C_i\}$ and
$T_j:=C_j\cap(C_{i_0}\setminus\{x_0\})$, for all $j\in J$.
Since
$|J|=d(x_0)-1>|C_{i_0}|-1\ge\card{\bigcup_{j\in J}T_j}$
and $\card{\bigcup_{j\in J}T_j}\le n-1$, the assumptions of the
lemma are satisfied, and, by the inductive hypothesis applied to $\{T_j\}_{j\in J}$, there exists a nonempty
$S\subseteq J$ such that
\[
  \card{\bigcap_{j\in S}T_j}=|S|-1.
\]
\end{samepage}
Notice that
\[
\begin{aligned}
  \card{C_{i_0}\cap\bigcap_{j\in S}C_j}
  &=\card{\left((C_{i_0}\setminus\{x_0\})
      \cap\bigcap_{j\in S}C_j\right)\sqcup\{x_0\}}\\
  &=\card{(C_{i_0}\setminus\{x_0\})
      \cap\bigcap_{j\in S}C_j}+1\\
  &=\card{\bigcap_{j\in S}(C_j\cap(C_{i_0}\setminus\{x_0\}))}+1\\
  &=\card{\bigcap_{j\in S}T_j}+1\\
  &=|S|
\end{aligned}
\]
Thus, setting $K=S\cup\{i_0\}$, we have $\emptyset \neq K \subseteq [m]$ and 
\[\card{\bigcap_{i\in K}C_i}
=\card{C_{i_0}\cap\bigcap_{j\in S}C_j}
=|S|=|K|-1,\]
so $K$ is the desired subset of indices.

\end{proof}

The hypothesis of Lemma \ref{lemma} is sharp. Indeed, if $C_1=\cdots=C_m=C$ with $|C|=n$, then $\left|\bigcap_{i\in K}C_i\right|=n$ for every nonempty \(K\subseteq[m]\). Thus, the conclusion requires \(|K|=n+c\), which is impossible if \(m<n+c\). Hence, the condition \(m\geq |\bigcup_{i=1}^m C_i|+c\) cannot be weakened in general.

\section{Main results}

\begin{proposition}
\label{question}
If $\F=\{A_i\}_{i\in[m]}$ is an indexed family of finite sets such that
\mbox{$m\ge\card{\bigcup_{i\in[m]}A_i}+1$}, then, for every integer $t$ with $\card{\bigcup_{i\in[m]}A_i}+1 \leq t\leq m$, there exists
$S\subseteq[m]$ such that
\[
  |S|+\card{\bigcup_{i\in S}A_i}=t.
\]

\end{proposition}

\begin{proof}

Without loss of generality, we may assume that
$\bigcup_{i\in[m]}A_i=[n]$, for some $n \geq 0$. Hence $m\ge n+1$.
Set $1 \leq c \leq m-n$ and $q=m-n-c$. Define the set $X:=[n+q]$.
Thus, consider the new indexed family $\{C_i\}_{i\in[m]}$
defined by $C_i:=X\setminus A_i\ \forall i\in[m]$.
This family has $m$ indices and
$m=(n+q)+c\geq \card{\bigcup_{i\in[m]}C_i}+c \geq \card{\bigcup_{i\in[m]}C_i}+1$, so we can apply Lemma \ref{lemma}.
Therefore, there exists a nonempty subset $K\subseteq[m]$ such that
\[
  \card{\bigcap_{i\in K}C_i}=|K|-1.
\]

Let $s:=\card{\bigcup_{i\in K}A_i}$, then notice that
\[
\begin{aligned}
  \card{\bigcap_{i\in K}C_i}
  &=\card{\bigcap_{i\in K}(X\setminus A_i)}\\
  &=\card{X\setminus\bigcup_{i\in K}A_i}\\
  &=n+q-s.
\end{aligned}
\]
So $n+q-s=|K|-1$, which implies
$s=n+q-|K|+1=m-c-|K|+1$.
Moreover, if we consider the family $\{A_i\}_{i\in K}$,
it has $|K|$ indices and $|K|+s=m-c+1$.
Since the construction holds for every $1 \leq c \leq m-n$, it follows that $|K|+s$ can attain all integer values in $[n+1,m]$.
This concludes the proof.
\end{proof}

The special case with $m > \card{\bigcup_{i\in[m]}A_i}+1$ and $t=m-1$ of Proposition \ref{question} provides an affirmative answer to Question 2.2 of Bouchard.

\begin{theorem}
\label{main}
The assertions $\UC_x$ hold for every integer $x$ satisfying
$1\leq x\leq \lfloor\frac n2\rfloor+1$.
\end{theorem}

\begin{proof}
    The result follows immediately by combining Proposition \ref{question} with Proposition 2.3 in \cite{Bouchard2024}.
\end{proof}

\end{document}